\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Uniform multiplicity bounds for Tokushige's Problem 12 at k = 6},pdfauthor={Angelo Mellino}}
\title{Uniform multiplicity bounds for Tokushige's Problem 12 at $k=6$}
\author{Angelo Mellino \\ \small Belgium}
\date{Preprint $\cdot$ Version 2.0 $\cdot$ 13 December 2026}
\begin{document}
\maketitle
\begin{abstract}

Given nineteen ordered ternary words of length nineteen, consider the words whose distances from all three constant translates of the centre at rank \(i\) differ from \(38/3\) by less than \(i\). We prove by finite computation that every such list admits at least \textbf{24,460,611} words. The previous guarantee was 9,355,341. We first condition the exclusion counts on the second centre. We then partition the surviving words by their symbol counts inside each block of that centre and bound the union of exclusions separately in each cell. The smallest value of this relaxation is certified by an integer search. We reproduce the count of 27,163,047 for a list from the earlier computation. Two further lists illustrate the information lost by the relaxation.

\end{abstract}
\section*{1. Statement}

Write \(V=\mathbb F_3^{19}\) and let \(\mathbf 1\) denote the constant word of ones. For \(u,w\in V\) define

\[g(u,w)=\max_{s\in\mathbb F_3}\operatorname{abs}(38/3-d(u,w+s\mathbf 1)),\]

where \(d\) is Hamming distance. For an ordered list \(U=(u_1,\ldots,u_{19})\in V^{19}\), repetitions allowed, let \(N(U)\) count the words \(w\) satisfying \(g(u_i,w)<i\) for every \(i\). This is the instance \(k=6\) of Tokushige's question {[}1{]}.

\textbf{Theorem 1 (computer-assisted).} The minimum over all such lists satisfies

\[24\,460\,611\ \leq\ \min_U N(U)\ \leq\ 27\,163\,047.\]

The upper endpoint comes from {[}3, §5.4{]}. The change relative to {[}3{]} is an increase of 15,105,270 in the guaranteed number of solutions. Neither endpoint is asserted to be the exact minimum. The proof concerns this fixed dimension only. The weaker graph burning question does not impose all three simultaneous distance conditions.

The numerical claims below can be regenerated from the separate computational reproducibility package. Section 6 distinguishes the integer optimisation from the underlying extremal problem.

\section*{2. The initial counting argument}

Let \(c_t(x)\) be the number of occurrences of \(t\) in \(x\). Since \(d(u,w+s\mathbf1)=19-c_{-s}(w-u)\), the test at rank \(i\) is equivalent to \(\operatorname{abs}(3c_t(w-u_i)-19)<3i\) for each \(t\). Integrality gives

\[7-i\le c_t(w-u_i)\le 6+i.\]

This reduction is the ternary band identity of {[}2, Theorem 3.2{]}. Ranks 13 through 19 are automatic. At rank 12 a constant difference still fails. Subtracting \(u_1\) from every centre and from \(w\) preserves every difference. Assume henceforth that \(u_1=0\). The first band \(B\) consists of words whose histograms are permutations of \((7,6,6)\). Its cardinality is \(3\binom{19}{7}\binom{12}{6}=139\,675\,536\).

For \(i\ge2\) let \(C_i(v)\) consist of words of \(B\) failing rank \(i\) at centre \(v\). Let \(M_i=\max_v\operatorname{card}(C_i(v))\). For a fixed centre with counts \(h_a\), record the numbers \(T_{at}\) of positions with centre letter \(a\) and word letter \(t\). Each table has weight \(\prod_a h_a!/\prod_{a,t}T_{at}!\). Its column sums specify the word histogram and its cyclic diagonal sums \(\sum_a T_{a,a+t}\) give the difference histogram. Enumerating all nonnegative rows of the required sums, then filtering by the column sums, gives the following values (single.py).

\begin{center}\begin{tabular}{@{}rrrr@{}}
\toprule\noalign{}
Rank & Maximum loss & Rank & Maximum loss \\
\midrule\noalign{}
2 & 85,549,797 & 8 & 41,778 \\
3 & 45,477,153 & 9 & 5,949 \\
4 & 18,272,493 & 10 & 657 \\
5 & 5,463,918 & 11 & 45 \\
6 & 1,216,668 & 12 & 3 \\
7 & 230,148 & & \\
\bottomrule\end{tabular}\end{center}

Their sum exceeds \(\operatorname{card}(B)\) by 16,583,073, as in {[}2, Remark 9.1{]}. The joint calculation in {[}3{]} avoids this deficit. Section 3 regenerates the minimum number of words passing the first three ranks as 34,587,000. The sum of \(M_i\) from 4 to 12 is 25,231,659. Subadditivity therefore leaves at least 9,355,341 words. This already answers the existence question. Conditioning the later losses more precisely leads to the stronger bound.

\section*{3. Conditioning on the second centre}

Write \(u=u_2\) and let \(S\) consist of words passing the first two ranks. Put \(B_h=\operatorname{card}(S)\), where \(h\) is the histogram of \(u\) in nonincreasing order. Coordinate permutations, multiplication of every word and centre by a common nonzero scalar, and separate constant translations of centres preserve the counts. The six affine permutations of the alphabet realise every permutation of the three letters. There are 40 nonincreasing profiles, including those with zero or repeated parts.

For \(3\le i\le12\) put \(D_i(h)=\max_v\operatorname{card}(S\cap C_i(v))\). These maxima depend only on \(h\). In particular the minimum through rank 3 for this profile is \(B_h-D_3(h)\). The union bound gives

\[N(U)\ge C(h):=B_h-\sum_{i=3}^{12}D_i(h).\]

\textbf{Lemma 2.} The minima over \(h\) of \(B_h-D_3(h)\) and \(C(h)\) are 34,587,000 and 22,577,943, respectively.

\textbf{Finite verification.} The joint table \(m_{ab}\) of \(u,v\) counts positions with letters \(a,b\). Two pairs with the same table differ by a coordinate permutation. The action \((a,b)\mapsto(sa+\alpha,sb+\beta)\) has order 18. Its sign \(s\) must be common. For example, with \(u\) having counts \((6,6,7)\), the choices \(v=2\mathbf1-u\) and \(v=u\) give 34,587,000 and 54,125,739 survivors through rank 3.

There are \(\binom{27}{8}=2\,220\,075\) tables. No nonidentity translation fixes one, since its cycles have length three. Each of the nine involutions fixes one index and pairs the other eight. Four nonnegative weights of sum at most nine determine a fixed table. The orbit count is therefore \((2\,220\,075+9\binom{13}{4})/18=123\,695\). Selecting the lexicographically largest image retains one table per orbit, including those with stabilisers.

For each representative, process each occurrence of \((a,b)\) once. From three zero histograms of weight one, a letter \(x\) increments entries \(x,x-a,x-b\) of the respective histograms. Add weights at equal states. Each extension has a unique prefix and last letter. A state may be discarded if any of the first two histograms exceeds its upper limit or if the sum of its lower deficits exceeds the remaining length. Neither condition permits a valid completion. At termination sum all surviving weights for \(B_h\) and the failing third histograms for each loss. Taking the indicated extrema gives the lemma (count.cpp, pairs.txt). Section 4 supplies a second computation.

\section*{4. Cellwise control of exclusions}

Constant translations of a word act freely and preserve all tests. Exactly one word in each orbit of \(B\) has seven zeros. Work with this representative and divide the coordinates into blocks of lengths \(h_a\) on which \(u=a\). For such a word let \(T\) be the table of Section 2. The cells of \(S\) in this normalisation are precisely the tables with row sums \(h\), column sums \((7,6,6)\) and

\[5\le\sum_a T_{a,a+t}\le8\qquad(t\in\mathbb F_3).\]

Each representative has a unique table. Conversely every assignment realising that table lies in the prescribed bands. The number in the cell is \(q_T=\prod_a h_a!/\prod_{a,t}T_{at}!\).

For an additional centre with table \(m\) relative to \(u\), let \(p_{i,m,T}\) count representatives in cell \(T\) failing rank \(i\). A permutation within each block maps any realisation of \(m\) to any other and preserves the cell. Thus these individual losses are well defined. A common cyclic rotation of all columns of \(m\) translates the centre by a constant and changes no loss. No table is fixed by a nontrivial rotation, since its total is 19. The number of options at each rank is consequently \(b_h=\prod_a\binom{h_a+2}{2}/3\).

\textbf{Lemma 3.} With \((z)_+=\max(0,z)\), every list of profile \(h\) satisfies

\[N(U)\ge R(h):=3\min_{m_3,\ldots,m_{12}}\sum_T\left(q_T-\sum_{i=3}^{12}p_{i,m_i,T}\right)_+\ge C(h).\]

\textbf{Proof.} In a cell, the union of failures has size at most both its capacity and the sum of individual losses. Subtraction gives the positive part. Sum over disjoint cells, restore the three translates and minimise over the options. Dropping the positive parts gives the second inequality because \(3\sum_T q_T=B_h\) and \(3\max_m\sum_T p_{i,m,T}=D_i(h)\). The relaxation minimises over all ten-tuples of options, one at each rank. No joint alignment of different centres is assumed. The argument allows coincident options.

\textbf{Counting the losses.} In each block fix a sorted centre. Enumerate the distinct arrangements of the letters prescribed by the word row. For blocks longer than nine, process the centre letters successively, retaining the used word histogram and the difference histogram. Increment both for each possible word letter without exceeding the row quotas. The same prefix argument proves exactness. Convolve the three block distributions by multiplying weights and adding histograms. The sum is \(q_T\). Summing only failing histograms gives \(p_{i,m,T}\). The resulting 40 bases and 400 maxima agree with Lemma 2 (refine.cpp, cross.txt).

\section*{5. Exact minimisation for the critical profiles}

Only five profiles have \(C(h)<24\,500\,000\). The smallest \(C(h)\) among the other 35 is 24,755,814 at \((9,6,4)\). The table gives full word counts, including all three translates.

\begin{center}\begin{tabular}{@{}lrrrr@{}}
\toprule\noalign{}
Profile & Cells & Options & \(C(h)\) & \(R(h)\) \\
\midrule\noalign{}
(7,6,6) & 91 & 9,408 & 22,577,943 & 24,460,611 \\
(7,7,5) & 84 & 9,072 & 23,137,776 & 24,776,346 \\
(8,6,5) & 78 & 8,820 & 22,796,436 & 24,835,914 \\
(8,7,4) & 60 & 8,100 & 24,246,216 & 24,924,675 \\
(9,5,5) & 66 & 8,085 & 23,686,701 & 25,045,152 \\
\bottomrule\end{tabular}\end{center}

\textbf{Optimisation.} For a partial assignment keep the residual capacities \(r_T\), initially \(q_T\). At each choice replace \(r_T\) by \((r_T-p_{i,m,T})_+\). This is exact for the relaxed objective because all losses are nonnegative. Put \(L_i(m)=\sum_T p_{i,m,T}\) and \(d_i=\max_m L_i(m)\). No completion can reduce the sum of residual capacities by more than the sum of the remaining \(d_i\). Thus branches whose lower estimate is at least the incumbent can be discarded. Ordering options by decreasing \(L_i\) permits discarding a whole suffix when \(\sum_T r_T-L_i(m)-\sum_{j>i}d_j\) reaches the incumbent. A bound using the updated vector applies only to the current choice. Every unpruned branch is continued to the next rank. This is a finite branch-and-bound calculation {[}4{]}.

\textbf{Separate decision check.} Let \(z_T=\sum_i p_{i,m_i,T}\). In representative units the relaxed cost equals

\[C(h)/3+\sum_i(d_i-L_i(m_i))+\sum_T(z_T-q_T)_+.\]

This follows by expanding each positive part. To refute a proposed value \(3W\), the two corrections may sum to at most \(W-C(h)/3-1\). At each step subtract the deficiency and the increment of each excess from this budget. Either correction can only increase. A negative budget therefore excludes the entire subtree. At \((7,6,6)\) the budget is 627,555. The program threshold.cpp evaluates a tuple attaining each proposed value and finds no strictly cheaper tuple. Section 7 details the checks. Lemma 3 and the other 35 bounds now give the lower half of Theorem 1.

\section*{6. An explicit upper bound}

The following list reproduces the count reported in {[}3, §5.4{]}. The final seven centres are zero. The right column is the number of words satisfying all ranks up to and including the indicated rank.

\begin{center}\begin{tabular}{@{}rlr@{}}
\toprule\noalign{}
Rank & Centre & Survivors \\
\midrule\noalign{}
1 & 0000000000000000000 & 139,675,536 \\
2 & 0000001111112222222 & 54,125,739 \\
3 & 2222221111110000000 & 34,587,000 \\
4 & 2200110121021221000 & 29,333,223 \\
5 & 1100220212012112000 & 27,672,450 \\
6 & 2201102102010012221 & 27,278,187 \\
7 & 1102201201020021112 & 27,186,606 \\
8 & 0210120221100111202 & 27,167,205 \\
9 & 0120210112200220101 & 27,163,596 \\
10 & 2121002121001022021 & 27,163,095 \\
11 & 1212001212002011012 & 27,163,050 \\
12 & 0021112102020022121 & 27,163,047 \\
\bottomrule\end{tabular}\end{center}

\textbf{Verification.} Enumerate the ternary digits of \(-w\) in blocks of ten and nine. For each half and each rank tabulate the histogram of the corresponding part of \(u_i-w\). The sign reverses the order of two symbols and preserves the test. Every pair of halves determines one word and conversely. Adding their histograms and testing \(\operatorname{abs}(3c_t-19)<3i\) gives each word its first failing rank, or records success. This visits \(59\,049\cdot19\,683=1\,162\,261\,467\) words. The prefix counts in witness.txt agree at all nineteen ranks. The final count proves the upper half of Theorem 1.

\subsection*{Why individual tables do not determine the answer}

Consider the lists in listA.txt and listB.txt. For every rank they have identical tables relative to the same second centre. This is checked by directly tallying the ordered letter pairs. Yet the same full enumeration gives 27,296,967 and 27,284,301 survivors, respectively. Their difference of 12,666 proves that the individual tables do not determine \(N(U)\) pointwise. The positions of failures within a cell affect their union. This example does not prove a strict gap between the optimal relaxed cost and the true minimum. The remaining interval has width 2,702,436.

\section*{7. Verification and scope}

The decision calculation in threshold.cpp constructs cells by columns and fixes the sum of each extra centre to zero modulo three. Exactly one constant shift does so because \(19\equiv1\pmod3\). It partitions each block by the extra centre letter. Enumerating the word histograms in the first two subblocks determines the third by subtraction. Negative entries are rejected. The product of the three multinomial coefficients counts the assignments. Combining the blocks and summing the masses with \(\max_t\operatorname{abs}(3c_t-19)\ge3i\) regenerates the losses. This method checks the capacities and recomputes the objective at the proposed minimisers before testing for strict improvements.

For \(b\) options per rank, a cut at rank \(i\) discards \(b^{12-i}\) complete tuples. If \(e_i\) edges are cut there, the disjoint pruned subtrees satisfy \(\sum_i e_i b^{12-i}=b^{10}\) for each critical profile. The script coverage.py checks this identity and the node counts using arbitrary-precision integers. The identity follows by telescoping the node-count recurrence. It is an accounting check only. It cannot certify that any individual cut is sound. The independent enumeration below tests the decisions directly.

All prefix weights are at most \(3^{19}<2^{31}\). Ten first-band losses sum to at most \(10\operatorname{card}(B)<2^{31}\). The decision check uses signed 64-bit counts for the weights and separate edge totals. The largest deviation is 38. The programs use integer arithmetic throughout. The supplied run log records the compiler and numerical outputs. The proof is computer-assisted and has not been formally verified.

\subsection*{Independent computational checks}

The program cellengine.c enumerates block words directly for lengths up to 12. For longer blocks it splits positions into two halves, groups the assignments of each half by their word and difference histograms, then adds the paired histograms and multiplies their frequencies. The unique split counts every assignment once. This regenerates the first three ranks on every orbit and the 33,257,460 individual loss entries for the five critical profiles. The program search.c tests children individually without sorted suffix cuts. For each profile it rejects costs below the proposed value and finds a tuple when equality is allowed. The program cube\_count.c checks the upper witness using all three shifted Hamming distances on every word.

\section*{8. A separate lower-bound check}

The same loss tables allow a shorter verification of the lower endpoint. For each cell fix an integer \(a_T\) between zero and \(D=10^6\). Since \(D x_+\ge a_T x\) for every real \(x\), a lower bound in full words is \(3\,\mathrm{ceil}(A/D)\), where

\[A=\sum_T a_T q_T-\sum_{i=3}^{12}\max_m\sum_T a_T p_{i,m,T}.\]

Indeed, multiply each cell inequality by its weight, use the largest weighted loss separately for each rank and round up in integer representative units. The supplied vectors use the lexicographic cell order. The program weighted.py checks their ranges and evaluates all maxima with integer arithmetic.

\begin{center}\begin{tabular}{@{}lrr@{}}
\toprule\noalign{}
Profile & Numerator & Certified lower bound \\
\midrule\noalign{}
(7,6,6) & 8,005,499,679,880 & 24,016,500 \\
(7,7,5) & 8,162,915,641,522 & 24,488,748 \\
(8,6,5) & 8,178,301,889,398 & 24,534,906 \\
(8,7,4) & 8,307,370,137,278 & 24,922,113 \\
(9,5,5) & 8,326,386,083,402 & 24,979,161 \\
\bottomrule\end{tabular}\end{center}

Four weighted bounds exceed 24,460,611. Thus only the (7,6,6) search is essential for Theorem 1 once the integer loss tables and the simple bounds are verified. We retain all five searches to establish the exact relaxation values in Section 5. The weights alone would guarantee 24,016,500 words.

\subsection*{Contributions and disclosure}

Angelo Mellino directed the project and determined its scope. ChatGPT (OpenAI) and Claude (Anthropic) contributed extensively to mathematical development, implementation, computational checks and literature review. ChatGPT prepared this revision using those materials. The computational checks share mathematical assumptions. No independent human verification is claimed. No claim of historical priority is made.

\subsection*{References}

{[}1{]} N. Tokushige, \emph{Alon's transmitting problem and multicolor Beck--Spencer lemma}, Electronic Journal of Combinatorics 32(3) (2025), P3.22, §3.2, Problem 12. \href{https://doi.org/10.37236/13255}{DOI} $\cdot$ \href{https://arxiv.org/abs/2406.19945v3}{Preprint}.

{[}2{]} Korea Superintelligence Labs (Machina Mathematica), \emph{Alon's transmitting problem for the Hamming graph H(n,3): Tokushige's Problem 12 at k = 1,2, and the burning number of H(6,3)}, \href{https://lean.up.railway.app/papers/hamming-burn-v1.pdf}{Version 1}, Theorem 3.2 and Remarks 9.1--9.4. The joint counts for ordinary balls in Remarks 9.2--9.3 are a methodological precedent.

{[}3{]} A. Mellino, \emph{Tokushige's Problem 12 at k = 6: an exact computational proof}, \href{https://hexagonmath.org/pdf/2611.01429v1}{Hexagon 2611.01429v1}, 2026.

{[}4{]} A. H. Land and A. G. Doig, An automatic method of solving discrete programming problems, Econometrica 28 (1960), 497--520. \href{https://doi.org/10.2307/1910129}{DOI}.

\end{document}